\documentclass[12pt,letterpaper]{article}
\usepackage[left=65bp,right=65bp,top=67bp,bottom=64bp,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,booktabs}
\definecolor{ink}{HTML}{142C40}
\definecolor{teal}{HTML}{006B65}
\definecolor{rust}{HTML}{AC4527}
\definecolor{quiet}{HTML}{456075}
\usepackage[colorlinks=true,urlcolor=teal,linkcolor=teal,citecolor=teal]{hyperref}
\hypersetup{pdftitle={Sharp reconstruction from tensor powers and projector moments},
 pdfauthor={Michael J Reale, Ph.D.},pdfsubject={Graviterra | Independent composition}}
\makeatletter
\def\ps@journal{%
  \def\@oddhead{\sffamily\small\color{teal}GRAVITERRA\hfill\rmfamily\color{quiet}Tensor powers and projector moments}%
  \def\@oddfoot{\small\color{quiet}M.~J.~Reale\hfill\color{teal}\thepage}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\makeatother
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\R}{\mathbb R}
\newcommand{\dn}{\mathord{\downarrow}}
\newcommand{\mx}{\operatorname{Max}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\Dref}[1]{\texttt{#1}}
\newcommand{\topic}[1]{\section{\texorpdfstring{\color{ink}#1}{#1}}}
\newcommand{\tagline}[1]{\par\smallskip{\sffamily\bfseries\color{teal}#1}\enspace}
\newtheorem{thm}{Theorem}

\newtheorem{cor}[thm]{Corollary}

\begin{document}
\thispagestyle{empty}
{\sffamily\small\bfseries\color{teal}GRAVITERRA\hfill 23 DECEMBER 2026}\par
\smallskip\hrule\bigskip
{\sffamily\bfseries\fontsize{20.74}{25}\selectfont\color{ink}
Sharp reconstruction from tensor powers\\and projector moments\par}
\medskip
{\large Michael J Reale, Ph.D. \quad {\small AI assistance from ChatGPT Astra}}\\
{\sffamily\color{quiet}Graviterra}\par
\bigskip

\tagline{Abstract}
An orthogonal projector drawn once is used in independent trials.
For finite supports with at most $h$ maximal subspaces each, the range of
the order-$h$ moment determines those subspaces. For an $m$-atom law,
the order-$m$ operator recovers all locations and weights, even against
unrestricted rivals. Both bounds are sharp. On any $2m$ prescribed
planar slopes we construct two laws agreeing through order $m-1$.

\topic{One experiment, two records}
Let $V$ be a vector space over a field $k$. For a family $\A$ of
subspaces and $n\ge1$ set
\[
 R_n(\A)=\sum_{A\in\A} A^{\otimes n}\ \subseteq V^{\otimes n}.
\]
These are algebraic tensors. The $n$ vectors may vary independently
within a single choice of $A$. A fresh choice of subspace in each
slot would give $(\sum_{A\in\A}A)^{\otimes n}$ by distributivity.
Keeping the choice fixed is essential.

For a law $\mu$ on orthogonal projectors in a real Euclidean space
of finite dimension set
\[
 M_n(\mu)=\int P^{\otimes n}\,d\mu(P).
\]
If the law has finite support with image spaces $\A$, then
$\im M_n(\mu)=R_n(\A)$. For example, let $L$ be a line in a plane
$H$, and put positive mass at the projectors onto $0,L,H$.
Every range is simply $H^{\otimes n}$. The first moment already
distinguishes the three weights when the locations are known.
Theorem~\ref{thm:recover} recovers locations and weights from order three
even against a competing law of unrestricted support.

The bounds assume exact data. Order measures uses per shared draw.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Record & Comparison class & Sufficient order\\
\midrule
Tensor subspace & At most $h$ maximal members each & $h$\\
Tensor subspace & Arbitrary rival, $d=\max_i\dim A_i>0$ & $\max(h,d,d+h-2)$\\
Moment operator & Arbitrary rival, target at most $m$ atoms & $m$\\
\bottomrule
\end{tabular}
\end{center}
{\small\color{quiet}In rows 1 and 2 the target is finite with $h\ge1$ maximal members. Row 1 assumes a nonempty finite rival.}
\newpage
\topic{The maximal subspaces}
Write $\dn\A=\{C\le V:C\subseteq A\text{ for some }A\in\A\}$.
Let $\mx\A$ be the subfamily of inclusion-maximal members. Assume
$\mx\A=\{A_1,\ldots,A_h\}$ is finite and nonempty and that every
member lies in one of these. This includes every nonempty finite
family. There is no dimension restriction here.

\begin{thm}\label{thm:sub}
Over every field, for any $n\ge h$,
\[
 C^{\otimes n}\subseteq R_n(\A)
 \quad\Longleftrightarrow\quad C\in\dn\A .
\]
Consequently for any family $\B$,
$R_n(\B)\subseteq R_n(\A)$ is equivalent to $\dn\B\subseteq\dn\A$.
\end{thm}
\begin{proof}
The forward implication is the only one requiring proof. If $C$
lies in none of the $A_i$, choose $x_i\in C\setminus A_i$.
Extend the nonzero class of $x_i$ to a basis of $V/A_i$ and
pull its coordinate functional back to $f_i$ on $V$. The form
$f_1\otimes\cdots\otimes f_h$ kills each $A_i^{\otimes h}$, yet
takes value one on $x_1\otimes\cdots\otimes x_h$. For $n>h$
repeat $f_1,x_1$ in the extra slots. The assertion for $\B$
follows by testing each member separately.
\end{proof}

For two nonempty finite families with at most $h$ maximal members
each, equality in degree $h$ is equivalent to equality of their
maximal subfamilies. Indeed apply the theorem both ways and take
the maximal elements of the common downward closed set. Equality
then holds in every degree. The empty family and the singleton
$\{0\}$ give identical positive-degree records. Distinguishing
these requires a separate convention.

\tagline{Sharpness over every field}
Take $h\ge2$ and the $h$ coordinate hyperplanes in $k^h$.
Each basis word of length $n<h$ omits some letter, so the record
is the entire tensor space. Change the basis by replacing $e_1$
by $e_1+e_2$. The new coordinate hyperplanes give the same lower
records. Their member omitting $e_2$ has equation $x_1=x_2$,
absent in the original list even in characteristic two.
Theorem~\ref{thm:sub} separates the families at degree $h$.

\tagline{What the closure retains}
For a sequence $W=(W_n)_{n\ge1}$ let $D(W)$ consist of all $C$
with $C^{\otimes n}\subseteq W_n$ for every $n$.
Then $R(\A)\le W$ termwise exactly when $\A\subseteq D(W)$.
Thus $D\circ R$ is a closure operator on families. Under the
hypotheses above its value is precisely $\dn\A$.
\newpage
\topic{Equality against an unrestricted family}
The number of maximal members on the target side suffices for
a one-way inclusion test. Equality with an arbitrary competitor
presents a second issue. A $d$-plane and its coordinate hyperplanes
agree through degree $d-1$.

\begin{thm}\label{thm:unbounded}
Under the hypotheses of Section 2 suppose
$d=\max_i\dim A_i$ is finite and positive. Set
$N=\max\{h,d,d+h-2\}$. For every family $\B$,
\[
 R_N(\B)=R_N(\A)\quad\Longrightarrow\quad \dn\B=\dn\A .
\]
\end{thm}
\begin{proof}
Each $B\in\B$ lies below some $A_j$ by Theorem~\ref{thm:sub}.
Suppose a maximal $A_i$ is absent from $\B$. Let $r=\dim A_i$,
necessarily positive. Choose functionals $f_1,\ldots,f_r$ on $V$
restricting to a basis of $A_i^*$. When $h\ge2$, first choose
one $j\ne i$ and take $f_1$ zero on $A_j$ but nonzero on $A_i$,
possible by incomparability. The alternating form
\[
 (v_1,\ldots,v_r)\longmapsto\det(f_p(v_q))_{p,q=1}^r
\]
annihilates every proper subspace of $A_i$ in degree $r$ and also
annihilates $A_j$ when chosen. For each remaining maximal member
different from $A_i$, append a functional vanishing on that member
and nonzero on $A_i$. At most $N$ slots have been used. Pad to $N$
with functionals nonzero on $A_i$. This form kills $R_N(\B)$ and is
nonzero on $A_i^{\otimes N}$, a contradiction.
\end{proof}

\tagline{Sharpness when the field has enough lines}
In a plane, $s+1$ distinct lines span the powers of every line in
degree $s$. Indeed a linear form annihilating these powers evaluates
on $v^{\otimes s}$ as a homogeneous binary polynomial of degree $s$
with $s+1$ projective roots, hence vanishes identically. This
also holds at $s=0$ with scalar powers. For $d=1$ use two distinct
$h$-subsets of $h+1$ planar lines. The case $h=1$ follows from
coordinate hyperplanes, with degree one minimal for $d=1$.

For $h,d\ge2$, take $A_i=U\oplus L_i$ in $U\oplus k^2$ with
$\dim U=d-1$ and $h$ distinct planar lines. Replace $A_1$ by its
coordinate hyperplanes in an adapted basis. A basis word in $A_1$
of length $n<d+h-2$ either omits some basis letter of $U$ or
uses at most $h-2$ letters from $L_1$. In the latter case apply
the planar interpolation just proved to those slots with the other
$h-1$ lines. All lower records agree and $A_1$ has disappeared.
\newpage
\topic{The operator retains the law}
Now let $V=\R^d$ with $d\ge1$, and let
$\mathcal P=\{P:P^\mathsf T=P,\ P^2=P\}$ have its Borel sets.
This compact set contains the projectors of every rank, including
zero. For a probability law $\mu$ on $\mathcal P$, use the moments
of Section 1 with $M_0(\mu)=1$.

\tagline{An observation model}
Draw $P$ once. At a chosen unit vector $v$ return a binary response
of success probability $\|Pv\|^2=v^\mathsf T Pv$. For $n$
conditionally independent responses at freely chosen settings,
the joint success probability is the expectation of the product
of these quadratic forms. Homogeneity extends each argument to all
vectors. Polarizing in each argument recovers the expectation of
every product of $n$ entries, exactly the entries of $M_n$.

For a finite law with atoms $P_i$ and weights $w_i>0$,
\[
 \langle z,M_n z\rangle=\sum_i w_i\|P_i^{\otimes n}z\|^2.
\]
The kernel is the intersection of the individual kernels.
Taking orthogonal complements proves the range assertion of Section 1.

\begin{thm}\label{thm:recover}
If $\mu$ has at most $m\ge1$ atoms and is supported on them,
then $M_m(\mu)$ determines $\mu$ among all Borel probability
laws on $\mathcal P$.
\end{thm}
\begin{proof}
Under the standard identification of the tensor of endomorphisms
with endomorphisms of the tensor space, multiply the first two
endomorphism factors. This linear contraction takes $M_n$ to
$M_{n-1}$ for $n\ge2$ by $P^2=P$. Hence the expectations of all
polynomials of degree at most $m$ in the entries are available.

For $Q\in\mathcal P$ the discrepancy
\[
 D_Q(P)=\|P-Q\|_{\rm F}^2
       =\Tr P+\Tr Q-2\Tr(PQ)
\]
is affine in $P$. If $Q_1,\ldots,Q_s$ are the distinct atoms,
$s\le m$, the nonnegative polynomial $\prod_i D_{Q_i}(P)$ has
zero expectation. Any law with the same moment must be supported
on its zero set, exactly this list. For each $i$ the weight is
\[
 \mu(\{Q_i\})=
 \frac{\int\prod_{j\ne i}D_{Q_j}(P)\,d\mu(P)}
      {\prod_{j\ne i}D_{Q_j}(Q_i)}.
\]
The denominator is positive, with empty products equal to one.
\end{proof}

\tagline{Reading the certificate}
Choose a basis vector uniformly from an orthonormal eigenbasis
of $Q$. Predict its response by its eigenvalue, zero or one.
The conditional mismatch probability for $P$ is $D_Q(P)/d$ by
summing the errors over the basis. With independent choices for
each $Q_i$, the support test measures the probability of a mismatch
in every slot, multiplied by $d^s$.
\newpage
\topic{Sharpness on prescribed planar lines}
\begin{thm}\label{thm:slopes}
For $d\ge2$ fix $2m$ distinct finite slopes in a coordinate plane,
$m\ge1$. There are two probability laws, each positive on exactly
$m$ of the corresponding lines, whose supports partition these
lines and whose moments agree exactly at orders $0\le n<m$.
\end{thm}
\begin{proof}
Order the slopes $t_1<\cdots<t_{2m}$. On the chosen plane the
projector onto the line of slope $t$ is
\[
 P(t)=\frac1{1+t^2}
 \begin{pmatrix}1&t\\ t&t^2\end{pmatrix},
\]
extended by zero on the orthogonal complement. Write
$L(z)=\prod_{i=1}^{2m}(z-t_i)$. For every polynomial $p$ of
degree at most $2m-2$,
\[
 \sum_{i=1}^{2m}\frac{p(t_i)}{L'(t_i)}=0 .
\]
Indeed compare coefficients of $z^{2m-1}$ in the Lagrange identity
\[ p(z)=\sum_i p(t_i)\frac{L(z)}{(z-t_i)L'(t_i)}. \]

Put $c_i=(1+t_i^2)^{m-1}/L'(t_i)$. Every entry of
$P(t)^{\otimes n}$ for $0\le n<m$ has denominator $(1+t^2)^n$
and numerator of degree at most $2n$. After multiplication by
$(1+t^2)^{m-1}$ it is a polynomial of degree at most $2m-2$.
The identity gives
\[
 \sum_i c_i P(t_i)^{\otimes n}=0\quad(0\le n<m).
\]
The order-zero equation says $\sum_i c_i=0$. The signs alternate
because $L'(t_i)$ has $2m-i$ negative factors. Normalize the
positive and negative parts by their common total mass. The
resulting laws have disjoint supports, so any higher-order agreement
would contradict Theorem~\ref{thm:recover} and contraction.
\end{proof}

\tagline{A four-line example}
For slopes $-2,-1,1,2$, the coefficients are proportional to
$(-5,4,-4,5)$. Thus one law puts masses $4/9,5/9$ at slopes
$-1,2$ and the other puts $5/9,4/9$ at $-2,1$.
Both first moments on the plane equal
$\operatorname{diag}(1/3,2/3)$. At order two, the expectation
of $P_{11}P_{12}$ is $-1/15$ for the first and $1/15$ for
the second. In dimension one only $0$ and $I$ occur and the
first moment determines their masses for every law.
\newpage
\topic{When finitely many orders suffice}
The following consequences separate two questions. One asks whether
some finite list determines the entire record of a specified object.
The other asks for an order that works uniformly over a class.

\begin{cor}\label{cor:finite}
In finite ambient dimension, a family is determined up to its full
positive-degree record by finitely many orders against arbitrary
families if and only if it has finitely many maximal members.
A probability law on $\mathcal P$ is determined among all such laws
by finitely many moments if and only if it has finite support.
\end{cor}
\begin{proof}
Every subspace in a family lies below a maximal member by finite
dimension. If there are finitely many maximal members, apply
Theorem~\ref{thm:unbounded}. The all-zero record, including that of
the empty family, is recognized by $R_1=0$.

Conversely each observed tensor subspace is finite dimensional.
Select a basis from the spanning pure tensors and keep a subspace
of the family witnessing each basis element. For finitely many
orders only finitely many subspaces are used. If these orders
determine the full record, this finite subfamily generates the
whole sequence. Unless the record is zero, Theorem~\ref{thm:sub}
applied to the subfamily places every original member in its
downward closed set. Thus every original maximal member was selected.

For laws, sufficiency follows from Theorem~\ref{thm:recover}.
To prove necessity, let $n$ be the greatest observed order. The set
$\{P^{\otimes n}:P\in\mathcal P\}$ is compact in a finite-dimensional
space. By Carath\'eodory's theorem its convex hull is compact,
since a bounded number of terms suffice for every convex combination.
The mean lies in this convex hull, by approximation with finite
averages or by separation. A finite atomic law therefore matches
$M_n$ and all lower orders. An infinite-support law cannot be
uniquely determined by these data.
\end{proof}

\tagline{All orders}
For arbitrary laws, all moments together determine all integrals
of polynomials in the entries. These polynomials contain constants
and separate points of the compact space $\mathcal P$. Uniform
density by Stone--Weierstrass gives agreement on every continuous
function and hence equality of Borel probability measures.

\tagline{Labelled flags}
For a fixed list of labelled cuts $A_1,\ldots,A_\ell$, form the
block projector $\bigoplus_j P_{A_j}$ on $V^{\oplus\ell}$.
The labelled blocks recover each cut separately, including repeated
cuts. Order $m$ of this joint projector determines a law on at most
$m$ flags, by Theorem~\ref{thm:recover}. Here the same entire flag
is held fixed throughout each group.
\newpage
\topic{Prior work and the proof record}
\tagline{Polynomial separation}
Vidal, Ma and Sastry \cite[Theorem 1]{VMS} describe real subspace
unions by homogeneous equations of degree equal to the number of
subspaces. Theorem~\ref{thm:sub} uses independent arguments for
the factors. This distinction matters over finite fields. In a
plane over a finite field the finite family of all lines covers
every point. An alternating determinant vanishes on the tensor
square of each line but is nonzero on the tensor square of the plane.

\tagline{Positive measures}
Equation (5.8) of Bendory, Dekel and Feuer \cite{BDF} gives a
product certificate for positive atomic measures on a sphere.
The connection is exact. For $P\in\mathcal P$ set
$x_P=(2P-I)/\sqrt d$ in the Frobenius inner product. Then
\[
 \|x_P\|_{\rm F}=1,\qquad
 1-\langle x_P,x_Q\rangle_{\rm F}=2D_Q(P)/d .
\]
Our support certificate is the restriction of that product up to
scale and an affine change of its value. Idempotence lets one
recover all lower orders from a single tensor. The general grouped
mixture model of Vandermeulen and Scott \cite{VS} uses a broader
class of latent distributions. Its $2m-1$ identifiability threshold
uses a bound on the competing mixture size. We offer a comparison
of exact records and a formalization, without a priority claim.

\tagline{Lean evidence}
The Lean 4.37.1 project compares 53 statements and replays its
supporting modules. The grade with index $j$ has degree $j+1$.
\Dref{finite\_classification} and \Dref{two\_families} cover finite
families over every field. \Dref{unrestricted} treats arbitrary rivals.
\Dref{lagrangeLaws} gives the weights on prescribed slopes.
\Dref{finite\_plane} checks the finite-field example.
\Dref{recover\_trials} and \Dref{average\_mismatch} cover
conditionally independent trials with a shared draw. These comparisons concern
exact data and retain the stated dimension and support assumptions.

{\small\tagline{Authorship}
Michael J Reale directed the research. ChatGPT Astra is an AI system
used for mathematical development, Lean formalization, literature
comparison and drafting.}

\end{document}